\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,textcomp}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{25A1}{\ensuremath{\square}}
\DeclareUnicodeCharacter{220E}{\ensuremath{\blacksquare}}
\begin{document}
\section{The covering number C(51, 11, 2) is
28}\label{the-covering-number-c51-11-2-is-28}

Tom Ball · Frontier Research Laboratory\\
{30 November 2026}

\textbf{Abstract.} We prove that 28 blocks of 11 points are necessary
and sufficient to cover every pair on 51 points. The upper bound uses
Franco Atzeni's archived construction. The lower bound is an elementary
counting argument that also allows repeated blocks. The accompanying
Lean development checks both bounds.

\textbf{Keywords:} covering designs; exact covering numbers; formal
verification. \textbf{MSC 2020:} 05B05.

\subsection{1. The result}\label{the-result}

A pair covering of a set of \emph{v} points is an indexed family of
\emph{k}-element subsets in which every pair of distinct points appears
in some subset. Its minimum size is \emph{C}(\emph{v}, \emph{k}, 2).

\textbf{Theorem.} \emph{C}(51, 11, 2) = 28. The lower bound holds with
repetitions allowed, and the upper bound uses distinct blocks.

\textbf{Upper bound.} The La Jolla Coverings Repository records a
28-block design credited to Franco Atzeni, dated 26 August 2025 {[}1{]}.
The accompanying archive gives the blocks and their provenance. A direct
check verifies 28 distinct 11-element sets and all 1,275 pairs. The Lean
proof checks block size and pair coverage for these rows after changing
the labels from 1--51 to 0--50.

\subsection{2. Counting around a degree-five
point}\label{counting-around-a-degree-five-point}

Suppose there are 27 blocks. Each point lies in at least five since it
must meet 50 others and each occurrence supplies ten places. Call a
point \emph{tight} if its degree is five; it meets every other point
exactly once. Let \emph{L} be the number of tight points and \emph{E}
the sum of degree excesses above six for all other points. Counting the
297 incidences gives \emph{E} = \emph{L} − 9, so \emph{L} ≥ 9.

Fix a tight point \emph{x}. Its five blocks partition the other points
into classes of ten, one class per block after removing \emph{x}. For
one class \emph{A}, let ℓ count its tight points and \emph{e} its
excess. For the 22 blocks avoiding \emph{x}, let
\emph{n}\textsubscript{\emph{i}} be the size of the intersection with
\emph{A}. Their occupancies sum to 50 − ℓ + \emph{e}, since each point
in \emph{A} has one occurrence with \emph{x}. They must supply all 400
pairs between \emph{A} and the other four classes, so

Σ\textsubscript{\emph{i}} \emph{n}\textsubscript{\emph{i}}(11 −
\emph{n}\textsubscript{\emph{i}}) ≥ 400.

Each tight point of \emph{A} has four occurrences away from \emph{x},
and each gives a singleton intersection with \emph{A}: a second point
from \emph{A} would repeat a pair from the block through \emph{x}. These
singleton blocks are distinct across the tight points of \emph{A}. Thus
there are at least 4ℓ singleton intersections.

\subsection{3. Forcing two blocks to carry the same
points}\label{forcing-two-blocks-to-carry-the-same-points}

For each integer \emph{n}, (\emph{n} − 3)(\emph{n} − 4) ≥ 0 and equals 6
at \emph{n} = 1. Add this quantity to \emph{n}(11 − \emph{n}) to get
4\emph{n} + 12. Summing over the 22 blocks gives

400 + 24ℓ ≤ 4(50 − ℓ + \emph{e}) + 264, ~ hence ~ 28ℓ ≤ 64 + 4\emph{e}.

Summing over the five classes yields 28(\emph{L} − 1) ≤ 320 + 4(\emph{L}
− 9), so \emph{L} ≤ 13 and \emph{E} ≤ 4. It follows that each class has
at most two tight points. The anchor was arbitrary, so every block
contains at most three tight points. Also, for our chosen anchor at
least one class has ℓ = 2 and \emph{e} = 0: otherwise ℓ ≤ 1 + \emph{e}
in every class, giving \emph{L} − 1 ≤ 5 + \emph{E} = \emph{L} − 4.

Take that class. Its occupancy sum in the 22 blocks is 48, and there are
at least eight singleton intersections. Write \emph{s}(\emph{n}) = 1 if
\emph{n} = 1 and 0 otherwise. The nonnegative integer quantity

\emph{D}(\emph{n}) = (\emph{n} − 2)(\emph{n} − 3) − 2\emph{s}(\emph{n})

is 2 at \emph{n} = 4 and at least 6 for \emph{n} ≥ 5. The identity
\emph{D}(\emph{n}) + \emph{n}(11 − \emph{n}) + 2\emph{s}(\emph{n}) =
6\emph{n} + 6 bounds the sum of \emph{D} by 6 · 48 + 6 · 22 − 400 − 16 =
4. Therefore no residual block meets the class in more than four points,
and at most two meet it in four.

Any tight point \emph{y} outside the chosen class and distinct from
\emph{x} must meet all ten class members in its four blocks avoiding
\emph{x}. Its meetings with the two tight class members use different
singleton intersections. The remaining two blocks must meet the class in
four points each, since 1 + 1 + 4 + 4 = 10. Consequently all such
\emph{y} lie in the same two blocks. There are at least \emph{L} − 3 ≥ 6
of them, contradicting the limit of three tight points per block. This
rules out 27 blocks; a smaller cover could be padded to 27 by repeating
a block. ∎

\subsection{4. Reproduction and credits}\label{reproduction-and-credits}

Unpack \texttt{Covering-51-11-2-Proof-v1.zip}, check
\texttt{SHA256SUMS}, and run \texttt{sh\ verify-51.sh} on Lean 4.33.1.
The exact result is \texttt{LowDegreeCovering.Case51.min51\_11}; its
axiom audit reports \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. The proof does not require Mathlib or a SAT solver.

Tom Ball directed the project. ChatGPT (OpenAI) assisted in developing
the lower-bound argument, formalizing the proof, checking the
construction, and preparing this preprint. The construction is Atzeni's.
This preprint has not been peer-reviewed and makes no claim of
historical priority.

\textbf{{[}1{]}} Daniel M. Gordon, \emph{La Jolla Coverings Repository},
v1.2.1, Zenodo.
\href{https://doi.org/10.5281/zenodo.24119701}{doi:10.5281/zenodo.24119701}.
The archived design is reused under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}; the Lean
transcription relabels the points.
\end{document}